\documentclass[11pt,a4paper]{article}
\usepackage[margin=29mm]{geometry}
\usepackage{amsmath,amsthm,amssymb,mathtools}
\usepackage[hidelinks]{hyperref}
\IfFileExists{microtype.sty}{\usepackage{microtype}}{}
\hypersetup{pdfauthor={Siyuan Li},pdftitle={No stationary minimal two-colour Poisson matching in the plane for Euclidean length}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}

\newcommand{\dist}{\operatorname{dist}}
\newcommand{\ind}{\mathbf 1}
\newcommand{\calD}{\mathcal D}
\newcommand{\calG}{\mathcal G}
\newcommand{\norm}[1]{\left\lVert#1\right\rVert}
\newcommand{\abs}[1]{\left\lvert#1\right\rvert}
\title{No stationary minimal two-colour Poisson matching\\in the plane for Euclidean length}
\author{Siyuan Li}
\date{}
\begin{document}
\maketitle
\vspace{-2em}
\begin{abstract}
We give a negative answer to Question 3 of Holroyd on matching two independent planar Poisson processes. A minimal matching admits a calibrating Lipschitz function with stationary increments. Its asymptotic slope has norm strictly below one. After subtraction of the slope, a smoothed version has arbitrarily small mean square gradient. A local replacement then contradicts a multiscale lower bound for the imbalance tested against Lipschitz functions. The proof allows extra randomness and requires neither ergodicity nor any bound on lengths or crossings.
\end{abstract}

\section{The question and the mechanism}

Let $\mathcal R,\mathcal B$ be independent unit intensity homogeneous Poisson point processes on $\R^2$. A perfect matching $M$ is a simple point process of ordered pairs $(r,b)$, with $r$ red and $b$ blue, in which each point occurs exactly once in its colour's coordinate. We write $|\cdot|$ for Euclidean norm. A matching is \emph{minimal} if for each finite list of distinct pairs and every permutation $\pi$,
\[
 \sum_{i=1}^m |r_i-b_i|\le \sum_{i=1}^m |r_i-b_{\pi(i)}|.
\]

\begin{theorem}\label{thm}
There is no joint law of $(\mathcal R,\mathcal B,M)$ invariant under simultaneous translations by $\Z^2$ under which $M$ is almost surely a minimal perfect matching. In particular there is no such law invariant under all translations of $\R^2$.
\end{theorem}

This answers Holroyd's Question 3 \cite{H}. It leaves open the question of an invariant matching subject only to noncrossing, and the question of minimality without stationarity. The distinction between length and its powers matters here. Holroyd, Janson and W\"astlund \cite[Theorem 7]{HJW} give existence for positive exponents below one in the two-colour planar setting. The nonexistence theorem of Huesmann, Mattesini and Otto \cite[Theorem 1.3]{HMO} concerns exponents strictly above one and stationary ergodic laws. Their discussion after Question 1.2 explicitly sets aside the endpoint. The attribution concerning length on page 2 of \cite{AG} to their work therefore does not supply a proof for this case.

Write $\nu=\mathcal R-\mathcal B$ for the signed counting measure. The proof uses two different estimates on squares of side $R=2^n$. With probability bounded below, a Lipschitz test supported in the square earns at least $cR^2\sqrt n$ against $\nu$. A compactly supported test bound of this order also appears in \cite[Lemma 2.5]{HMO2}. We include an elementary version. On the other hand, a calibrating function $f$ maximizes the pairing locally. We can replace $f$ in the square by its limiting affine profile plus a small multiple of the test. The cost of passing to the affine profile is $o(R^2\sqrt n)$ in mean. This last estimate uses a discrete flow for the noise and smoothing at a fixed large scale. It needs no decorrelation of the matching from the points.

All constants denoted by $C,c$ below are positive and may change from line to line. Probabilistic statements concern the given joint law, including any extra randomness in the matching.

\section{A stationary calibration}

Assume for contradiction that such a law exists. Use its canonical space with the sigma field generated by counts in bounded Borel sets, and let $T_k$ translate all configurations by $-k$ for $k\in\Z^2$. Each $T_k$ is invertible and measure preserving. The atoms of a locally finite simple counting measure on Euclidean space admit a measurable enumeration. Indeed, visit the half-open unit cubes in a fixed order, and within each take the limit of the ordered lists of centres of successive dyadic subdivisions, repeating each centre according to the count and using a fixed tree order. Distinct atoms in a cube separate after finitely many levels. We use this both for points and for pairs in $\R^4$. Thus finite comparisons, the matching conditions and the evaluations below are measurable. Almost surely each colour has infinitely many points, by independence of counts in unit squares.

\begin{lemma}\label{cal}
There is a random $1$-Lipschitz function $f$ on $\R^2$, anchored by $f(0)=0$, such that almost surely
\begin{align}
 f(r)-f(b)&=|r-b|\quad ((r,b)\in M),\label{calibration}\\
 f(T_k\omega,x)&=f(\omega,x+k)-f(\omega,k)\quad(k\in\Z^2,\ x\in\R^2).\label{cocycle}
\end{align}
Consequently, whenever $g$ is $1$-Lipschitz and $g-f$ has compact support,
\begin{equation}\label{compare}
 \nu(g-f)\le 0.
\end{equation}
\end{lemma}

\begin{proof}
First construct an anchored function $F$ satisfying \eqref{calibration}. For a finite list of indices of matched pairs define a path cost by
\[
 c_\varnothing(x)=|x|,\qquad
 c_{iL}(x)=|x-r_i|-|r_i-b_i|+c_L(b_i).
\]
We have $c_L(0)\ge0$. Indeed, for a nonempty list, shortcut the return through $0$ by a direct step from the last blue to the first red. The resulting cyclic cost is the sum over consecutive indices $i,j$ of $|b_i-r_j|-|r_i-b_i|$. For distinct indices the sum is nonnegative by minimality, and any repeated index splits a cycle into two shorter cycles with the same combined cost. Each $c_L$ is $1$-Lipschitz. Thus
\[
 F(x)=-\inf_L c_L(x)
\]
is finite, anchored, $1$-Lipschitz and measurable as a countable construction. Prepending $i$ gives $F(r_i)\ge |r_i-b_i|+F(b_i)$, hence equality. We work on the invariant full-measure set where these conclusions hold for every integer translate, defining the function as zero elsewhere.

For an anchored random function define
\[
 (S_k F)(\omega,x)=F(T_k\omega,x-k)-F(T_k\omega,-k).
\]
These operators form an action and preserve calibration for the original configuration. Average $S_kF$ over $k\in\{0,\ldots,N-1\}^2$ to obtain $F_N$. Each average is again anchored, $1$-Lipschitz and calibrated. For fixed $j$ and $x$,
\begin{equation}\label{folner}
 \norm{(S_jF_N)(\cdot,x)-F_N(\cdot,x)}_\infty\longrightarrow 0
\end{equation}
by cancellation of common summands in the two translated squares, since each summand is bounded by $|x|$.

Here is a direct way to take limits while retaining the equalities on random pairs. Enumerate $\mathbb Q^2$ as $(q_i)_{i\ge1}$ and equip the product of the coordinate $L^2$ spaces with squared norm
$\sum_i 2^{-i}(1+|q_i|)^{-2}\E|h(q_i)|^2$, restricting to finite norm. This Hilbert space contains the bounded sequence $F_N$. In the closed convex hull of each tail take the point of least norm. Its existence follows by applying the parallelogram identity to a minimizing sequence and its midpoints, which makes the sequence Cauchy. These least norms increase to a finite limit. Applying the same identity to two tail minimizers, whose midpoint belongs to the earlier hull, shows that they form a Cauchy sequence too. Therefore finite convex combinations of successive tails converge in this norm. A subsequence converges almost surely at every rational point, by choosing summable squared errors. The common Lipschitz bound gives a unique continuous extension $f$ of the limit and local uniform convergence along that subsequence. This gives measurable evaluations, including at random points by rational approximation, and preserves \eqref{calibration}. By \eqref{folner}, or simply by taking the simultaneous limits on all integer translates, $S_j f=f$ for all $j$, which gives \eqref{cocycle}.

Finally, sum $g(r)-g(b)\le f(r)-f(b)$ over the finitely many pairs with an endpoint in the support of $g-f$. This proves \eqref{compare} without any restriction on segments passing through that support.
\end{proof}

\begin{lemma}\label{slope}
There is a random vector $a$, invariant under all $T_k$, with $|a|<1$ almost surely, such that $u(x)=f(x)-a\cdot x$ satisfies
\begin{align}
 \E\abs{u(mk)/m}^2 &\longrightarrow 0\quad (m\to\infty,\ k\in\Z^2\text{ fixed}),\label{direction}\\
 R^{-1}\sup_{[-3R,3R]^2}|u| &\longrightarrow 0\quad\text{in probability as }R\to\infty.\label{uniform}
\end{align}
In particular $u$ is $2$-Lipschitz and satisfies \eqref{cocycle} in place of $f$.
\end{lemma}

\begin{proof}
For $k\in\Z^2$, the variable $f(mk)/m$ is the average of $f(k)\circ T_{jk}$ over $0\le j<m$. It converges in $L^2$ to a variable $b(k)$. Indeed, for the unitary operator $U$ given by composition with $T_k$, the Hilbert space is the orthogonal sum of the fixed space and the closure of the range of $I-U$, since a vector orthogonal to that range is fixed by $U^*$. The averages are identities on the former and tend to zero on the latter by telescoping and the contraction bound. For each $\ell\in\Z^2$, replacing $\omega$ by $T_\ell\omega$ changes the averages by at most $2|\ell|/m$. Hence $b(k)$ is invariant under every lattice shift. From
\[
 f(m(k+\ell))=f(mk)+f(T_{mk}\omega,m\ell)
\]
we get $b(k+\ell)=b(k)+b(\ell)$ in $L^2$, using invariance of $b(\ell)$ and preservation of the norm. By countability the invariance and additivity identities for the limits hold simultaneously almost surely. Thus $b(k)=a\cdot k$, with $a$ given by the two coordinate limits. The bounds $|b(k)|\le|k|$ imply $|a|\le1$ by density of rational directions. This proves \eqref{direction}. For \eqref{uniform} fix an integer $J$, take $m=\lfloor R/J\rfloor$ and use the points $mk$ with $\max_i|k_i|\le4J$. For large $R$ they come within $2R/J$ of every point of the box. Apply \eqref{direction} to this finite set of directions and the Lipschitz bound, then send $J$ to infinity.

It remains to exclude saturation. For any invariant event $A$,
$\E[\ind_A f(k)]=\E[\ind_A a\cdot k]$ follows by testing the averages above. This also holds for an invariant, finite-valued random lattice vector $k$ by splitting according to its value. On $H=\{|a|=1\}$ choose $k$ by rounding $ma$ to the nearest lattice point, and put $k=0$ off $H$. The choice is invariant with deterministic tie breaking. On $H$, write $k=ma+z$, $|z|\le1$. For any fixed $x$, uniformly there as $m\to\infty$,
\[
  |k-x|=m+a\cdot(z-x)+O_x(m^{-1}),
\]
by squaring and rationalizing. In particular
\[
 0\le \E[\ind_H(|k|-f(k))]
 =\E[\ind_H(|k|-a\cdot k)]\le C/m .
\]
Similarly $\E[\ind_H(|k|+f(-k))]\le C/m$. The bounds
$f(k)-|k-x|\le f(x)\le f(-k)+|k+x|$ now give
$\E[\ind_H |f(x)-a\cdot x|]=0$. Take rational $x$ and then use continuity. Thus on $H$ all matched displacements must be parallel by \eqref{calibration}.

Almost surely the Poisson sets are disjoint and no two disjoint red-blue pairs have parallel displacements. To see this, condition on the two counts in a bounded square. The unordered points of each colour have the distribution of independent uniform samples, independently between colours. This follows from the multinomial conditional probabilities of all finite Borel partitions, obtained by dividing the independent Poisson probabilities by the probability of the total. Coincidences have probability zero, and after fixing three distinct points the fourth would have to lie on a line. Take the finite union over choices and then exhaust the plane. There are infinitely many matched pairs, so $\PP(H)=0$.
\end{proof}

\section{Two estimates for the signed counts}
Let $R=2^n$ for integers $n\ge1$, $Q=[0,R]^2$, and let
$\xi_i=\nu(i+[0,1)^2)$ for $i\in\Z^2$. These are independent, centred, with variance $2$ and fourth moment $14$, as follows by expanding $\exp(e^t+e^{-t}-2)$. Write $\xi(h)=\sum_i\xi_i h(i)$ for a finitely supported restriction to the lattice. If $h$ is $K$-Lipschitz and supported in $[-2R,2R]^2$, then
\begin{equation}\label{round}
 \E|\nu(h)-\xi(h)|\le C K R^2 .
\end{equation}
Indeed each point costs at most $\sqrt2 K$ in rounding to its cell corner, and only points of $[-2R-2,2R+2]^2$ can contribute. This argument works for random $h$ as well.

\subsection{A supported Lipschitz test}
\begin{lemma}\label{lower}
There are constants $c_0,p>0$ and random $1$-Lipschitz functions $\varphi=\varphi_n$ supported in $Q$ such that, for all sufficiently large $n$,
\[
 \PP\{\nu(\varphi)\ge c_0 R^2\sqrt n\}\ge p.
\]
\end{lemma}
\begin{proof}
Use the $n$ dyadic levels of squares $U\subseteq Q$ of side $s=R, R/2,\ldots,2$. In centred coordinates $t,z$ rescaled by $s$ so that $U$ is $[-1/2,1/2]^2$, define the continuous tent
\[
 h_U=s(1/2-|t|)_+(1/2-|z|)_+,\qquad X_U=\xi(h_U).
\]
It is zero on and outside the boundary. On the middle half in each coordinate it is at least $s/16$, and there are at least $s^2/4$ lattice points in that middle square. Hence $\sum_i h_U(i)^2$ lies between $c s^4$ and $C s^4$. Expanding the second and fourth powers, independence and centring leave just diagonal terms and pairs of equal indices. Thus
\[
 c s^4\le \E X_U^2\le C s^4,\qquad
 \E X_U^4\le C\Big(\sum_i h_U(i)^2\Big)^2\le C s^8 .
\]
H\"older's inequality gives $\E|X_U|\ge(\E X_U^2)^{3/2}/(\E X_U^4)^{1/2}\ge c s^2$.

Start with $F=0$ and proceed from coarse to fine. On entering a square $U$, the old function has the bilinear form
\[
 F=s(K+A t+B z+D t z)
\]
there, since every coarser tent is bilinear on each child. Add $\sigma h_U$, taking $\sigma=\operatorname{sign}(X_U)$ if $A^2+B^2<H^2$, and $\sigma=0$ otherwise. Here $H=M_0\sqrt n$ for a large fixed $M_0$, and $\operatorname{sign}(0)=0$. No condition on coarser decisions is needed. All decisions are measurable and neighbouring modifications agree on their boundaries.

For a child indexed by signs $\alpha,\beta\in\{-1,1\}$, substitute $t=\alpha/4+t'/2$, $z=\beta/4+z'/2$ and use side $s/2$ for its coefficients. This gives
\[
 A'=A+D\beta/4-\sigma\alpha/4,\quad
 B'=B+D\alpha/4-\sigma\beta/4,\quad
 D'=D/2+\sigma\alpha\beta/2 .
\]
Thus $|D|\le1$ throughout. The mean of $(A')^2+(B')^2$ over the four children is
$A^2+B^2+(D^2+\sigma^2)/8\le A^2+B^2+1/4$.
Consequently on level $k$, starting at zero, the mean of $A^2+B^2$ over all squares is at most $k/4$ for every sample. At most a fraction $1/(4M_0^2)$ are skipped by the threshold on any level.

Where the threshold allows an addition, the old gradient of $F$ has norm at most $H+1$ throughout the square since $|D|\le1$, and $|\nabla h_U|\le1$ on each open child. Elsewhere the previous gradient bound is preserved. The final continuous function, extended by zero, has Lipschitz constant at most $H+2$. Indeed, each closed final square has this bound by continuity from its interior, and any line segment can be divided into finitely many pieces in such squares or the exterior.

There are $N=R^2/s^2$ squares per level. The missed gain on that level satisfies
\[
 \E\sum_{U\text{ skipped}}|X_U|
 \le \frac{\sqrt N}{2M_0}\Big(\sum_U \E X_U^2\Big)^{1/2}
 \le C R^2/M_0
\]
by samplewise Cauchy--Schwarz and then Jensen's inequality. Thus choosing $M_0$ large, the total $Y=\xi(F)$, a sum of nonnegative gains, satisfies
\[
 \E Y\ge c nR^2,\qquad
 \norm{Y}_2\le \sum_U \norm{X_U}_2\le C nR^2,
\]
where the last sum includes all levels. Splitting the expectation at $c nR^2/2$ and using Cauchy--Schwarz on the upper event gives a positive constant lower bound for the probability of that event. Take $\varphi=F/(H+2)$ and apply \eqref{round} and Markov's inequality. The rounding error divided by $R^2\sqrt n$ tends to zero in probability, which proves the claim with smaller constants.
\end{proof}

\subsection{A discrete divergence estimate}
Let $\calD=[-4R,4R)^2\cap\Z^2$ and orient its internal nearest-neighbour edges in the positive coordinate directions. Write $\Delta_e h=h(j)-h(i)$ for $e=(i,j)$, $\operatorname{div} J$ for outgoing minus incoming flow, and $\bar\xi$ for the average of $\xi_i$ over $\calD$.

\begin{lemma}\label{flow}
There is a random flow $J$ on the indicated edges such that
\[
 \operatorname{div}J(i)=\xi_i-\bar\xi,\qquad
 \E\sum_e J_e^2\le C(n+3)R^2 .
\]
\end{lemma}
\begin{proof}
Partition $\calD$ recursively into four equal half-open squares down to singletons. For a parent of side $s\ge2$ let $d_i$ be the mean on the child containing $i$ minus the parent mean. These differences telescope over levels. Within the parent, let $m_y$ be the mean of $d_{x,y}$ in row $y$. Along that row put on the rightward edge after site $x$ the partial sum of $d_{x',y}-m_y$ from the left end through $x$. In each column put on the upward edge after site $y$ the partial sum of $m_{y'}$ from the bottom through $y$. The full row and column sums vanish, so no flow through the boundary is needed. The combined divergence is $d_i$.

At a given level any edge receives a contribution from at most one parent. The $L^2$ norm of each child mean is $\sqrt{8}/s$, and that of the parent mean is $\sqrt2/s$. Thus each of the above partial sums has $L^2$ norm at most an absolute constant by the triangle inequality. For a fixed edge the contributions at different levels are uncorrelated. Indeed each is a linear combination of the $\xi_i$ whose coefficient vector is supported in its parent, constant on each child and of sum zero. Two different levels have disjoint parents or one parent lies inside a child of the other. The coefficient vectors are orthogonal in either case, and the covariance matrix of the counts is twice the identity. Summing over $n+3$ levels and $O(R^2)$ edges proves the estimate.
\end{proof}

For any random $2$-Lipschitz $w$ supported in $[-2R,2R]^2$, fix an integer $L\ge1$ and define on the lattice
\[
 w_L(i)=L^{-2}\sum_{j\in\{0,\ldots,L-1\}^2} w(i+j).
\]
For $L\le R$ this is supported in $\calD$ and $|w_L|\le CR$ by the support and Lipschitz bounds. Since $|w_L(i)-w(i)|\le 2\sqrt2 L$ and $\E|\xi_i|\le\sqrt2$, \eqref{round} gives
$\E|\nu(w)-\xi(w_L)|\le C L R^2$.
Summation by parts on the finite graph gives
\[
 \xi(w_L)=\bar\xi\sum_{i\in\calD}w_L(i)-\sum_e J_e\Delta_e w_L .
\]
As $\norm{\bar\xi}_2=\sqrt{2/|\calD|}$, the first term has expected absolute value at most $CR^2$. Applying Cauchy--Schwarz over both edges and samples to the second term yields
\begin{equation}\label{upper}
 \E|\nu(w)|\le C L R^2+C R\sqrt{n+3}\Big(\E\sum_e |\Delta_e w_L|^2\Big)^{1/2}.
\end{equation}

\section{A local replacement and the contradiction}
Take $p,c_0,\varphi$ from Lemma~\ref{lower}. By Lemma~\ref{slope} choose a constant $\varepsilon>0$ so small that $\PP(|a|>1-2\varepsilon)<p/4$. The events
\[
 \calG_R=\left\{|a|\le1-2\varepsilon,\quad
 \sup_{[-3R,3R]^2}|u|\le\varepsilon R\right\}
\]
have probability at least $1-p/2$ for large $n$. Here and in what follows suprema of continuous random functions on boxes are measurable by taking countable dense subsets.

On $\calG_R$, write $d(x)=\dist(x,Q)$ and, inside $[-2R,2R]^2$, set
\[
 v(x)=\min\{a\cdot x+\varepsilon d(x),\
            \max\{f(x),a\cdot x-\varepsilon d(x)\}\}.
\]
Put $v=f$ outside that box. On its boundary $d\ge R$, hence the formulas agree. Both $v$ and $v+\varepsilon\varphi$ are $1$-Lipschitz. In fact the latter is obtained by replacing $a\cdot x$ in both bounds by $a\cdot x+\varepsilon\varphi(x)$, because $d=0$ in $Q$ and $\varphi=0$ elsewhere. The two bounds are $1$-Lipschitz since $|a|+2\varepsilon\le1$, and maxima and minima preserve this property. The bound extends across the outer box by splitting a segment at the boundary.

Define $w=f-v$ on $\calG_R$ and $w=0$ otherwise. This is a random $2$-Lipschitz function supported in $[-2R,2R]^2$. On $\calG_R$ we have $w=u$ on $Q$, and the local optimality \eqref{compare} for $g=v+\varepsilon\varphi$ gives $\nu(w)\ge\varepsilon\nu(\varphi)$. Thus
\begin{equation}\label{gain}
 \PP\{\nu(w)\ge\varepsilon c_0 R^2\sqrt n\}\ge p/2
\end{equation}
for large $n$. No independence of these events is used.

We show that the smoothed gradient in \eqref{upper} has small energy. Set
\[
 \rho_R=(\varepsilon R)^{-1}\sup_{[-3R,3R]^2}|u|.
\]
Then $\rho_R\to0$ in probability by \eqref{uniform}. Whenever $d(x)>\rho_R R$ the clamping has no effect and $w(x)=0$, a statement also true off $\calG_R$. Fix $L$ and first consider edges $e=(i,i+e_j)$ such that $i+[0,L]^2\subset Q$, where $e_1,e_2$ are the coordinate vectors. Writing $e_{3-j}$ for the other coordinate vector gives by telescoping
\[
 \Delta_e w_L=\ind_{\calG_R}\frac1L\sum_{t=0}^{L-1}
 \frac{u(i+t e_{3-j}+L e_j)-u(i+t e_{3-j})}{L}.
\]
By Jensen's inequality, dropping the indicator and using stationary increments,
\[
 \E|\Delta_e w_L|^2\le
 \delta_L:=\max_{j=1,2}\E|u(L e_j)/L|^2\longrightarrow 0
 \qquad(L\to\infty)
\]
by \eqref{direction}. For every remaining edge $|\Delta_e w_L|\le2$. For fixed $0<\eta<1$, on $\{\rho_R\le\eta\}$ such an edge can contribute only if its initial point is within $\eta R+2L$ of the boundary of $Q$. Indeed, a nonzero summand requires a point of $i+[0,L]^2$ within $\eta R$ of $Q$, while this small box is not contained in $Q$. The number of these edges is at most $C(\eta R^2+(L+1)R)$ for $L\le R$, by counting lattice sites in the four boundary strips. On the exceptional event use the bound $C R^2$ for the total number of edges. Consequently
\[
 \limsup_{n\to\infty}R^{-2}\E\sum_e|\Delta_e w_L|^2
 \le C(\delta_L+\eta).
\]
Send $\eta$ to zero. By \eqref{upper}, for each fixed $L$,
\[
 \limsup_{n\to\infty}\frac{\E|\nu(w)|}{R^2\sqrt n}
 \le C\sqrt{\delta_L}.
\]
Sending $L$ to infinity contradicts \eqref{gain}. This proves Theorem~\ref{thm}.
\hfill$\square$

\section*{Scope of the Lean formalization}
The accompanying Lean~4 project targets the all-translations conclusion of
Theorem~\ref{thm}. The statement \texttt{PM.holroyd\_question\_three}
uses a joint law of three simple point configurations, independent Poisson
input counts on disjoint windows, and every finite permutation of partners.
The formal argument uses integer shifts of that law. It takes a weak
invariant average of calibrated functions and uses separate parameters for
the test amplitude and the width of the clamping bounds. The stronger
integer-stationarity statement is given here on paper.

\paragraph{AI disclosure.}
Siyuan Li set the research goals and acceptance criteria.
OpenAI Codex with GPT models developed the proof, drafted the manuscript,
wrote the Lean code and performed separate internal AI reviews.
No independent human verification or peer review is claimed.


\begin{thebibliography}{9}
\bibitem{AG}
O. Angel and N. Gadhiwala.
Unbalanced minimal matchings for measurable scale invariant costs on $\R^d$.
\href{https://arxiv.org/abs/2609.19426v1}{arXiv:2609.19426v1}, 2026.

\bibitem{H}
A. E. Holroyd.
Geometric properties of Poisson matchings.
\href{https://doi.org/10.1007/s00440-010-0282-y}{\emph{Probab. Theory Relat. Fields} \textbf{150} (2011), 511--527}.

\bibitem{HJW}
A. E. Holroyd, S. Janson and J. W\"astlund.
Minimal matchings of point processes.
\href{https://doi.org/10.1007/s00440-022-01151-y}{\emph{Probab. Theory Relat. Fields} \textbf{184} (2022), 571--611}.

\bibitem{HMO2}
M. Huesmann, F. Mattesini and F. Otto.
There is no stationary cyclically monotone Poisson matching in 2d.
\href{https://doi.org/10.1007/s00440-023-01225-5}{\emph{Probab. Theory Relat. Fields} \textbf{187} (2023), 629--656}.

\bibitem{HMO}
M. Huesmann, F. Mattesini and F. Otto.
There is no stationary $p$-cyclically monotone Poisson matching in 2d.
\href{https://doi.org/10.1214/24-EJP1171}{\emph{Electron. J. Probab.} \textbf{29} (2024), paper 106}.
Numbering here follows \href{https://arxiv.org/abs/2311.17687v1}{arXiv:2311.17687v1}.
\end{thebibliography}
\end{document}